\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A square-root lower bound for centered cubes from finite product grids},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Weak type (1,1) estimates for the centered Hardy-Littlewood maximal operator},
  pdfkeywords={Centered cubes, maximal function, product grids, cycle lemma}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Centered cubes and finite product grids]{A square-root lower bound for centered cubes\\
from finite product grids}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\mathbf d}
\DeclareMathOperator{\Bin}{Bin}

\begin{document}
\begin{abstract}
Let $C_n$ be the optimal weak type $(1,1)$ constant for the centered
Hardy--Littlewood maximal operator over axis-parallel cubes in $\R^n$.
We prove that $\liminf_{n\to\infty} C_n/\sqrt n>0.28838$.
A product grid with just four equally weighted sites per coordinate
already gives a coefficient greater than $0.09515$.
We randomize the grid spacings so that one level corresponds to the mean
of a binomial count at each scale. A ballot estimate controls returns to that level.
\end{abstract}
\maketitle

\section{Introduction}

For $b>0$ write $Q_b(x)=x+[-b/2,b/2]^n$ and $A_b\mu(x)=b^{-n}\mu(Q_b(x))$.
Let $M_nf=\sup_{b>0} A_b(|f|\,dx)$ and let $C_n$ be the least constant in
\[
  \lambda\,|\{M_nf>\lambda\}|\le C_n\|f\|_1
  \qquad(f\in L^1(\R^n),\ \lambda>0).
\]
Stein and Str\"omberg~\cite[Theorem~1]{SS} proved the upper bound
$O(n\log n)$ for centered dilates of any origin-symmetric convex body.
For cubes, Aldaz~\cite{Aldaz} proved that $C_n\to\infty$.
Aubrun~\cite{Aubrun} obtained a lower bound of order $(\log n)^{1-\varepsilon}$
for each $0<\varepsilon<1$, and Iakovlev and Str\"omberg~\cite{IS}
obtained one of order $n^{1/4}$.

\begin{theorem}\label{thm:main}
For centered axis-parallel cubes in $\R^n$,
\[
  \liminf_{n\to\infty}\frac{C_n}{\sqrt n}
  \ge L(2-1/\ell)>0.28838.
\]
Here $\ell=\log 2$ and $\displaystyle
 L(q)=\frac{1}{2\sqrt{2\pi}}\int_0^q
 \frac{1-\ell p}{\sqrt{p(1-p)}}\,dp$ for $0\le q<1$.
\end{theorem}

We prove Theorem~\ref{thm:main} using product grids with $m$ sites per axis.
Put $a=1-1/m$ and $P=P_m=2a-1/\ell$. Since $P_3<0<P_4$, this construction
first gives a positive range of scales at $m=4$. Fix $m\ge4$, so $0<P<1$.
For $\dd=(d_1,\ldots,d_n)\in[1,2^P]^n$ let $\mu_{\dd}$ be uniform on
$\prod_{i=1}^n\{0,d_i,\ldots,(m-1)d_i\}$. Set $J=\lfloor nP\rfloor$,
$b_j=2^{j/n}$, and
\[
 G_{n,m}=\sup_{\dd}\ m^{-n}
 \bigl|\{x\in\R^n:\max_{0\le j\le J} A_{b_j}\mu_{\dd}(x)\ge m^{-n}\}\bigr|.
\]

\begin{theorem}\label{thm:grid}
For each fixed integer $m\ge4$,
\[
 \liminf_{n\to\infty}\frac{G_{n,m}}{\sqrt n}\ge L(P_m),
 \qquad\text{with}\quad L(P_4)>0.09515 .
\]
\end{theorem}

\noindent\textbf{Overview of the proof.}
Let $K_j(x)$ count coordinates meeting two sites. Since $b_j^n=2^j$,
$f_j=A_{b_j}\mu_{\dd}$ equals $m^{-n}2^{K_j-j}$ wherever positive.
We randomize the grid so that $K_j(X)\sim\Bin(n,j/n)$ for $X$ sampled
from $f_j$. A ballot estimate controls returns to the level $m^{-n}$.
Section~\ref{sec:transfer} uses convolution to deduce
Theorem~\ref{thm:main} from Theorem~\ref{thm:grid}.

\section{One grid for all scales}\label{sec:grid}

Call a coordinate \emph{double} if its interval meets two sites and
\emph{single} if it meets one. Since $b_j<2\le2d_i$, no interval meets
three. Thus a nonempty intersection of $Q_{b_j}(x)$ with the grid
has $2^{K_j(x)}$ points, as used above.

\smallskip
\noindent\textbf{Choosing the spacings.}
Sample $X$ from $f_j$ by adding independent uniform noise in $Q_{b_j}(0)$
to a uniform grid point. In one coordinate of spacing $d$ and side
$1\le b\le2^P$, the centers covering $kd$ and $(k+1)d$ form the interval
$[(k+1)d-b/2,kd+b/2]$, empty if $b<d$. The $m-1$ overlaps are disjoint
since $b<2d$. On each the density is $2/(mb)$, so a double has
probability $2a(1-d/b)_+$.

We seek a spacing $d=2^S$, $0\le S\le P$, for which
$g(p)=2a\,\E(1-2^{S-p})_+$ equals $p$ on $[0,P]$. For $0\le p<P$,
right differentiation gives
\[
   g(p)+g'_+(p)/\ell=2a\,\Prob(S\le p).
\]
Indeed the difference quotients are bounded by $2a\ell$, and the
right derivative includes any mass at $S=p$. Thus the distribution
function must be $(p+1/\ell)/(2a)$ on $[0,P)$, tending to one at $P$.
Use $d_i=2^{S_i}$ at all scales, with independent $S_i$ of law
\[
   \Prob(S_i=0)=\frac1{2a\ell},\qquad
   \Prob(S_i\in ds)=\frac{ds}{2a}\quad(0<s<P).
\]
For $0\le p\le P$ this gives
\begin{equation}\label{eq:spacing}
  2a\,\E(1-d/2^p)_+
   =\frac{1-2^{-p}}{\ell}+\int_0^p(1-2^{s-p})\,ds=p .
\end{equation}
Write $\Prob_j$ for the joint law of the grid and the center sampled at
side $b_j$. By~\eqref{eq:spacing} the double indicators are independent
with mean $j/n$, so $K_j(X)\sim\Bin(n,j/n)$.

\smallskip
\noindent\textbf{Counting a center only once.}
For $j/n$ in a compact subinterval of $(0,P)$,
the probability of $K_j(X)=j$ is of order $n^{-1/2}$. A center may contribute
at many scales, so we keep it only when all later averages are smaller.
For fixed spacings let $E_j$ consist of those $x\in\R^n$ with $f_j(x)>0$,
$K_j(x)=j$, and $K_{j+h}(x)<j+h$ for $1\le h\le J-j$.
These sets are disjoint before averaging, with $f_j=m^{-n}$
on $E_j$. Hence
\begin{equation}\label{eq:sum}
  G_{n,m}\ge \E\sum_{j=0}^J m^{-n}|E_j|
           =\sum_{j=0}^J\Prob_j(X\in E_j).
\end{equation}

\section{Returns to the level}\label{sec:proof}

Take $p=j/n$ in a compact interval $I\subset(0,P)$.
Let $\mathcal D_j$ be the set of double coordinates at side $b_j$.
For any $j$-element set $D\subset\{1,\ldots,n\}$ write
$\Prob_{j,D}=\Prob_j(\,\cdot\mid\mathcal D_j=D)$.
Under this law the other $n-j$ coordinates remain independent, each
conditioned to be single. Let $N_h$ count those that become double by
side $b_{j+h}$ at the same center $X$. Doubles persist, so
$K_{j+h}(X)=j+N_h$. As $X$ was sampled from $f_j$, the condition
$f_j(X)>0$ holds almost surely even after conditioning. Thus, up
to a $\Prob_{j,D}$-null set,
\[
 X\in E_j\quad\Longleftrightarrow\quad N_h<h\quad\text{for all }1\le h\le J-j .
\]

\begin{lemma}[Transition probability]\label{lem:transition}
Under $\Prob_j$ a coordinate is single at side $b_j$ and double at
$b_j2^u$ with probability $F_p(u)=z\log_2 z+p(z-1)$, where $z=(1+2^u)/2$.
Uniformly for $0\le u\le P-p$,
\begin{equation}\label{eq:drift}
 F_p(u)=\tfrac12(1+\ell p)u+O(u^2),\qquad
 F_p(u)\le a(2^u-1)\le\rho u,\qquad \rho=\frac{a(2^P-1)}P<1 .
\end{equation}
Under $\Prob_{j,D}$, $N_h\sim\Bin(n-j,F_p(h/n)/(1-p))$ with mean $nF_p(h/n)$.
\end{lemma}

\newpage
\begin{proof}
Write $b=b_j$ and $b'=b2^u$. For adjacent sites at $0$ and $d$,
intersect $[-b/2,b/2]$ with $[d-b'/2,d+b'/2]$.
Since $(b'-b)/2\le(2^P-1)/2<1\le d$, the latter interval starts to the
right of $-b/2$ and ends beyond $b/2$. The intersection has length
$(bz-d)_+$. Subtract the old overlap $(b-d)_+$ and count both orientations.
Since $b'<2d$, no triple overlap occurs at side $b'$. Thus the $2(m-1)$
newly double regions are disjoint and lie inside the old single regions,
where the density is $1/(mb)$. Consequently,
\[
 F_p(u)=\frac{2a}{b}\E\big[(bz-d)_+-(b-d)_+\big]
       =z\log_2 z+p(z-1).
\]
Here $b\le bz=(b+b')/2\le2^P$, so~\eqref{eq:spacing} applies at
$\log_2(bz)\in[p,P]$ and at $p$. Taylor's theorem gives the uniform expansion.
Each orientation adds at most $(b'-b)/2$ in length. Convexity and $2^P<1+P$
give the remaining bounds. A coordinate is single with probability $1-p$,
so conditioning and independence give the binomial law.
\end{proof}

Since $\sup I<P$, we have $H=\lfloor\sqrt n\rfloor<J-j$ for large $n$.
Over the first $H$ steps the mean rate of new doubles is close to
$(1+\ell p)/2<1$. To control all prefixes at once we compare arrival times.

\begin{lemma}[Short-range ballot estimate]\label{lem:short}
For some $C>0$ and all sufficiently large $n$, uniformly in $p\in I$ and $D$,
\[
 \Prob_{j,D}(N_h<h\text{ for all }1\le h\le H)\ge 1-\gamma,
 \qquad \gamma=\tfrac12(1+\ell p)+CH/n<1 .
\]
\end{lemma}

\begin{proof}
Set $r=\gamma/(n-j)$. By~\eqref{eq:drift}, choosing $C$ large enough
bounds the probability that a given single changes by step $h\le H$
by $rh$. Assign it an auxiliary arrival time with mass $r$ at each step
$1,\ldots,H$ and mass $1-Hr$ at infinity, valid since $Hr=o(1)$.
Its distribution function dominates that of the change time through $H$.
Couple the two times by a common uniform quantile, independently across coordinates.

Let $R_i$ count auxiliary arrivals at step $i$ and put $Q=\sum_{i=1}^H R_i$.
Then $(R_1,\ldots,R_H,n-j-Q)$ is multinomial with $n-j$ trials and
probabilities $(r,\ldots,r,1-Hr)$. Thus the $R_i$ are exchangeable.
The coupling gives $N_h\le\sum_{i=1}^hR_i$ for $h\le H$, hence
\[
 \{N_h<h\text{ for all }1\le h\le H\}
 \supseteq
 \Big\{\sum_{i=1}^h R_i<h\text{ for all }1\le h\le H\Big\}.
\]

By Raney's cycle lemma~\cite[Lemma~4.5.2]{Gessel}, exactly $(H-Q)_+$
starts $0\le s<H$ satisfy $\sum_{i=1}^h R_{s+i}<h$ for all $1\le h\le H$
(indices modulo $H$). If $Q\ge H$ the last test fails. Otherwise repeat
the increments $1-R_i$ in both directions. The gain $H-Q>0$ per period
makes staying strictly above the starting height for one period equivalent
to doing so forever. The walk rises by at most one per step and visits
every integer height. A good start is exactly a last visit to its height,
since a later descent below it would force a return. Last visits $H-Q$
levels apart differ by one period. By exchangeability the event on the
right has probability $\E(H-Q)_+/H\ge1-\gamma$, as $\E Q=(n-j)Hr=\gamma H$.
\end{proof}

\begin{lemma}[Long-range tail]\label{lem:tail}
Uniformly in $p\in I$ and $D$,
\[
 \Prob_{j,D}(N_h\ge h\text{ for some }H<h\le J-j)=o(1).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:transition}, $N_h$ is binomial with mean at most $\rho h$.
Taking $t=\log(1/\rho)$ and using $1+x\le e^x$ in the binomial
exponential moment bound gives
\[
 \Prob_{j,D}(N_h\ge h)
 \le \exp\bigl(-th+\rho h(e^t-1)\bigr)
 =\exp\bigl(-h(\log(1/\rho)-1+\rho)\bigr).
\]
Since $0<\rho<1$ depends only on $m$, we have $\log(1/\rho)-1+\rho>0$
independently of $p$. Summing this geometric tail over $h>H$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
By the union bound and Lemmas~\ref{lem:short} and~\ref{lem:tail},
$\Prob_{j,D}(X\in E_j)\ge1-\gamma-o(1)=\tfrac12(1-\ell p)-o(1)$.
Summing over $D$ with weights $\Prob_j(\mathcal D_j=D)$ and applying
Stirling's formula uniformly on $I$ gives
\[
 \Prob_j(X\in E_j)\ge
 \Prob_j(K_j(X)=j)\big(\tfrac12(1-\ell p)-o(1)\big)
 =\frac{1-\ell p-o(1)}{2\sqrt{2\pi n p(1-p)}} .
\]
Restrict~\eqref{eq:sum} to $j/n\in I$, divide by $\sqrt n$, and pass
to the limit in the Riemann sum. Letting $I$ exhaust $(0,P)$ gives
the asserted integral bound.
\end{proof}

\section{From finite grids to integrable functions}\label{sec:transfer}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $n,m,\dd$ and convolve $\mu_{\dd}$ with a smooth nonnegative
approximate identity of mass one. The resulting functions have $L^1$
norm one. Their averages at sides $b_j$ converge to $f_j$ outside
the finite union of hyperplanes
\[
 x_i=kd_i\pm b_j/2
 \qquad(1\le i\le n,\ 0\le k<m,\ 0\le j\le J),
\]
a Lebesgue null set. At every other point with $\max_j f_j(x)\ge m^{-n}$,
the maximal functions eventually exceed $(1-\varepsilon)m^{-n}$ for
each $0<\varepsilon<1$. Fatou's lemma and the supremum over $\dd$
give $C_n\ge(1-\varepsilon)G_{n,m}$. Let $\varepsilon\downarrow0$ and
apply Theorem~\ref{thm:grid} for fixed $m$. Since $L$ is continuous on
$[0,1)$ and $P_m\uparrow 2-1/\ell$, letting $m\to\infty$ gives the result.
\end{proof}

\noindent\textbf{Numerical bounds.}
The substitution $p=\sin^2\theta$ gives
\[
  L(q)=\frac{\arcsin\sqrt q-
   (\ell/2)\bigl(\arcsin\sqrt q-\sqrt{q(1-q)}\bigr)}{\sqrt{2\pi}} .
\]
Since $1-\ell p>0$ on $(0,1)$, $L$ is strictly increasing in $q$.
For fixed $0<q<1$ the displayed expression decreases in $\ell$, since
$\arcsin\sqrt q\ge\sqrt q>\sqrt{q(1-q)}$. Using
$0.69314718<\ell<0.69314719$, round $P_4$ and $2-1/\ell$ down to
$q_1=0.05730495$ and $q_2=0.55730495$, respectively. In the displayed
formula use the upper bounds $\ell<0.69314719$ and $\pi<3.14159266$.

To bound the angles from below, use the first four terms of the
positive series
\[
  \arcsin x\ge x+x^3/6+3x^5/40+5x^7/112 \qquad(0\le x\le1).
\]
Apply this at $\sqrt{q_1}$ and, using
$\arcsin\sqrt{q_2}=\pi/4+\tfrac12\arcsin(2q_2-1)$ and
$\pi>3.14159265$, at $2q_2-1$. Rounding square roots in the numerator
down to eight decimal places gives
\[
 L(P_4)>L(q_1)>0.09515,\qquad
 L(2-1/\ell)>L(q_2)>0.28838 .
\]

\smallskip
\noindent\textit{Use of AI.}
OpenAI Codex assisted with the proof, drafting, and numerical checks.
The authors take full responsibility for the content of this paper.

\par\noindent\textit{Lean 4 source.} \href{https://github.com/alizeisnotalice/PTZ-Lean/tree/ffa50f261c2032b4648293e370d160c8652bf1e3/Papers/a-square-root-lower-bound-for-centered-cubes-from-finite-product-grids}{Paper-specific Lean 4 repository (fixed commit).}\par

\end{document}